\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={The probability of local filtering from PPT Bose extensions},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\newcommand{\CC}{\mathbb C}

\newcommand{\id}{\mathbf 1}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\sym}{\operatorname{Sym}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Local filtering from PPT Bose extensions]{The probability of local filtering from PPT Bose extensions}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}
\keywords{PPT extensions, local filtering, communication}
\begin{document}

\newcommand{\kk}{\mathbf k}
\newcommand{\ff}{\mathcal F}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\cI}{\mathcal I}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ww}{\omega}
\newcommand{\PP}{\mathcal P}
\newcommand{\ph}{\varphi}
\newcommand{\Sos}{\mathrm{SOS}}
\newcommand{\pzero}{p_{\mathrm{proj}}}
\newcommand{\pchan}{p_{\mathrm{loc}}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\ot}{\otimes}
\newcommand{\TT}{\mathcal T}
\newcommand{\rk}{r_{\kk}}
\newcommand{\bP}{\mathbb P}
\newcommand{\cE}{\mathcal E}

\begin{abstract}
How likely is it that conditioning on local successes
destroys a test for separability? We start with one-copy
marginals of states on symmetric powers that are positive
under partial transposition of every subset of the individual
registers. The target dimensions are fixed. Each site may use
an arbitrary trace-nonincreasing completely positive map and
the source dimensions may vary.

For a generic strictly PPT target we determine the optimal
probability up to factors independent of all the copy counts.
The law uses a finite collection of convex sets. Each site
that must remain quantum in a branch costs the inverse square
of its copy count. One extra dimension per site suffices.
At faces excluded by doubling any one site, adding white
noise of weight $\delta$ gives a further factor of precisely
order $\delta$.

In particular, to prepare a fixed strictly PPT entangled
bipartite state deterministically with $k$ copies at Bob,
the least number of bits Bob must send is
$2\log_2 k+O(1)$ even with unlimited feedback.
Near an excluded face the extra cost is
$\log_2(1/\delta)+O(1)$. The proofs use positive
polynomial cutoffs and a completion of the partial
transposes controlled by four local occupations.
\end{abstract}
\maketitle

\section{Filtering and communication}

Take a bipartite density matrix $\rho$ on $A\ot B$.
In the test we study, $\rho$ is the one-copy marginal
of a density matrix supported on $A\ot\sym^k B$
and positive under partial transpose (PPT) on every
subset of $A,B_1,\ldots,B_k$. We call this a PPT
Bose extension. All spaces are finite dimensional and
complex. The empty transpose is included. At $k=1$
the input may be any PPT state.

Suppose that Bob, who holds just one register, can
announce success and the parties keep the output only
in that case. How much can the state change? Here is
one consequence of our results. The parties may
optimize the original state and even the sizes of $A,B$.
They receive the one-register marginal on each side.
In the deterministic question they may use local
operations and classical communication (LOCC) with
a finite tree of public outcomes. Exact production
means equality of the density after auxiliary records
and the transcript are forgotten. Individual conditional
outputs can differ. A bit is a binary branch of the
public protocol, with the cost counted on a worst path
uniformly over any independent shared seed.
Timing conveys no extra information.

\begin{theorem}\label{th:opening}
Fix a bipartite entangled density $\tau$ with both
$\tau$ and its partial transpose positive definite.
\begin{enumerate}
\item The supremal probability of producing $\tau$ by one
product of local success operations from such an input
is $\Theta_\tau(k^{-2})$. The lower bound needs only
one extra dimension at Bob and a projection there.
\item The minimum number of bits from Bob for exact
deterministic production is $2\log_2 k+O_\tau(1)$.
One message suffices for the upper bound. The lower
bound allows unlimited messages from Alice.
\end{enumerate}
\end{theorem}

The upper and lower constants in this statement stay
fixed as $k$ grows. When the target changes with $k$,
they can matter. Write $\omega=\id/D$ on a target of
total dimension $D$.

\begin{theorem}\label{th:edge}
Suppose a fixed bipartite PPT state $\tau_0$ belongs
to an exposed face of the PPT states disjoint from the
one-copy marginals of PPT extensions to $B_1,B_2$
invariant under their exchange. For
$\tau_\delta=(1-\delta)\tau_0+\delta\omega$, the two
answers of Theorem~\ref{th:opening} are
\[
    \Theta(\delta/k^2), \qquad
    2\log_2 k+\log_2(1/\delta)+O(1),
\]
uniformly for $k\ge2$ and sufficiently small $\delta>0$.
At $\delta=0$ exact production is impossible with
positive probability even by finite LOCC.
\end{theorem}

For example every entangled extreme PPT state meets
the face hypothesis. We prove this below. The
three-by-three Tiles state gives a concrete instance.
Unlimited source dimension in the communication
question is significant. Our construction uses a tensor
product of many independent trials.

\subsection*{Relation to prior results}
The failure of symmetric extension tests under stochastic
local filtering already appears in Doherty, Parrilo and
Spedalieri \cite[Sec.~VIII]{DPS}. They discuss reversible
filtering and report a numerical change in the second
test on a filtered Choi state. Their hierarchies \cite{DPS,MP}
also supply the background for varying the number of
copies. Navascu\'es, Owari and Plenio \cite{NOP} prove
an inverse-square estimate on the distance to separable
states for PPT Bose extensions, with dimension dependence
on the repeated system. See also \cite{BC}.
Zeiss \cite[Theorems~1 and 8, Lemma~9]{Z} gives the
product of inverse squares for worst-case bipartite
distance in fixed dimensions admitting PPT entanglement,
a multipartite estimate using the two smallest counts,
and a moment formulation. At fixed input dimensions
a distance bound gives a probability bound for a fixed
entangled target by applying the product map to a nearby
separable state and testing against a separating witness.
The estimate inherits the source-dimension constants.
Here input dimensions can be unbounded. Our upper
bounds depend on output data alone. Multiple repeated
sites can contribute multiplicatively.

Permutation invariance without Bose support gives a
different answer. See Strelchuk and Oppenheim
\cite[Sec.~II A]{SO} for an erasure construction with
maximally mixed reductions and Zeiss
\cite[Proposition~6]{Z} for the general case. Choose
$j$ uniformly and place a PPT state $\tau$ on $AB_j$
with orthogonal erasure flags on the other registers.
Each $AB_i$ marginal is $\tau/k$ plus a flagged term
with Alice marginal $(1-1/k)\tau_A$. The companion
analysis \cite{Flags} gives a communication law for this
weaker test. Applying the same Stinespring isometry
in every slot preserves Bose support on enlarged slots
because tensor powers intertwine permutations. Discarding
the environments can destroy it. Two copies of a Bell
vector leave $\id_4/4$ on the two retained qubits, with
antisymmetric weight $1/4$. We allow arbitrary private
Kraus counts and use the weaker test on the output side.

\section{A finite set of rates}

At $m$ sites take target spaces $H_i$ of dimensions $d_i$,
$D=\prod_i d_i$, a positive integer profile
$\kk=(k_1,\ldots,k_m)$, and variable input spaces $E_i$.
Write $\PP$ for the fully PPT density matrices on
$\bigotimes_i H_i$. This means $\rho^{\Gamma_J}\succeq0$
for every subset $J$ of the sites, with transposes taken
in fixed product bases. Strict PPT means positive
definiteness in all these tests. A source $X$ is a
density matrix supported on $\bigotimes_i\sym^{k_i} E_i$
and PPT on \emph{every subset of the individual slots}.
Write $X_{\bf 1}$ for its one-copy marginal. For
completely positive trace-nonincreasing maps $\ff_i$
from $E_i$ to $H_i$, the output equation is
\begin{equation}\label{eq:out}
              (\bigotimes_i\ff_i)(X_{\bf 1})=p\tau .
\end{equation}
These maps are fixed before success is tested.
The supremum of $p$ is $\pchan(\tau)$, with the profile
understood. No attainment in unbounded dimension is
assumed. In $\pzero(\tau)$ use $E_i=\CC e_i\oplus H_i$
and just project off the vacuum $e_i$ at each site.
Thus $\pzero\le\pchan$. Every normalized output is fully
PPT by conjugating the Kraus operators at transposed sites.

For $S\subseteq[m]$ define $K_S$ as the convex hull
of tensors of any fully PPT state on $S$ with a pure
product on its complement. In particular $K_\varnothing$
is the fully separable set and $K_{[m]}=\PP$.
A nonempty family $\cA$ of subsets has associated body
and weight
\[
 C_\cA=\conv\bigcup_{S\in\cA}K_S,\qquad
 w_S=\prod_{i\in S}k_i^{-2},\qquad
 w_\cA=\min_{S\in\cA}w_S .
\]
Every body is compact and contains $\omega$ as an
interior point in the real affine space of trace-one
Hermitian matrices. Indeed the local projectors onto
basis vectors and the normalized two-term sums and
differences with relative phases $1,i$ span the Hermitians
and have the identity as a strictly positive combination.
Take tensor products and normalize. Define
\begin{equation}\label{eq:rates}
 \rk(\tau)=\max_{\tau\in C_\cA}w_\cA,\qquad
 \rk^\circ(\tau)=\max_{\tau\in\operatorname{int} C_\cA}w_\cA .
\end{equation}
Use zero for an empty maximum. The first maximum always
exists for $\tau\in\PP$. Neither list of bodies depends
on the profile.

\begin{theorem}\label{th:rates}
For each $\tau\in\PP$ there are positive constants $c,C$
independent of $\kk$ with
\begin{equation}\label{eq:main}
      c\,\rk^\circ(\tau)\ \le\ \pzero(\tau)
      \ \le\ \pchan(\tau)\ \le\ C\,\rk(\tau).
\end{equation}
The outer rates agree away from a finite union of convex
body boundaries. With $p$ either of the two suprema and
$B$ a closed trace-norm ball of sufficiently small fixed
positive radius centered at $\tau$ in the trace-one space,
\[
 \sup_{\sigma\in B\cap\PP}p(\sigma)=\Theta(\rk(\tau)).
\]
If $\tau$ is strictly PPT and $B$ small enough, also
\[
 \inf_{\sigma\in B}p(\sigma)=\Theta(\rk^\circ(\tau)).
\]
Constants in these two estimates may depend on the ball.
\end{theorem}

For instance, outside the convex hull over all proper
$S$, the two rates for a strictly PPT target are both
$\prod_i k_i^{-2}$. On two sites every proper $K_S$
consists of separable states. At the opposite end,
separable states always allow probability one, by
extending each product in their decomposition.

A \emph{weak} extension here is fully PPT and invariant
under permutations within each site, without a support
restriction. The next result provides a law on some
of the omitted boundaries as well as near them.

\begin{theorem}\label{th:sharp}
Write $\tau_\delta=(1-\delta)\tau_0+\delta\omega$
with $\tau_0\in\PP$. Suppose a Hermitian $A$ is
nonnegative on $\PP$, satisfies $\tr(A\tau_0)=0$ and
obeys $\tr(A\sigma)\ge\gamma>0$ on every weak extension
marginal doubling a site in a given nonempty list $I$.
For profiles repeating a nonempty subset of $I$ and
no other sites, both supremal probabilities at $\tau_\delta$
are
\begin{equation}\label{eq:sharp}
         \Theta\left(\delta\prod_{i=1}^m k_i^{-2}\right)
                        \qquad (0<\delta\le\delta_0).
\end{equation}
Here $\delta_0>0$ and the constants are independent of
the profile. At $\delta=0$ neither operation can have
positive success. More generally, for these same profiles
a product operation with output $\sigma$ has probability at most
$C\tr(A\sigma)\prod_i k_i^{-2}$ whenever
$\tr(A\sigma)\le\gamma/(2m)$.
\end{theorem}

\subsection*{Proof dependencies}
Sections~\ref{sec:mom} and \ref{sec:cut} give the
dimension-free upper bounds. Section~\ref{sec:lift}
constructs exact source matrices. It includes the
dependence on the PPT margin needed for the common
limit in \eqref{eq:sharp}. Section~\ref{sec:combine}
proves the stated rates and gives examples. The final
section passes from product maps to communication trees.

\section{Positive weighted reductions}\label{sec:mom}

Write $[x]=xx^*$. First represent $X$ as a finite
\emph{signed real} combination of
$\bigotimes_i[x_i]^{\ot k_i}$ with $\norm{x_i}=1$.
These matrices span the Hermitians on the Bose space.
Indeed the expectation of a Hermitian orthogonal to
their span vanishes on unit powers, hence by homogeneity on
all powers. Its coefficients in the monomial basis
$x^\alpha\bar x^\beta$ are zero since the change from
real and imaginary parts to $x,\bar x$ is invertible
over $\CC$. Thus the original Hermitian is zero.
Write $L$ for summation against the signed table.
In particular $L(1)=1$. Put
\[
       Z_i=\ff_i([x_i]),\qquad
       t_i=\tr Z_i,\qquad
       Z=\bigotimes_i Z_i,\qquad T=\prod_i t_i .
\]
We have $0\le t_i\le1$, $L(Z)=p\tau$ and $L(T)=p$.
The signed functional need not be positive on
arbitrary pointwise nonnegative polynomials.

\begin{lemma}\label{le:weight}
Let $h_i$ be real polynomials nonnegative on $[0,1]$ of
degree at most $a_i$. For $b_i\ge0$ and
$a_i+b_i\le k_i$,
\begin{equation}\label{eq:weight}
 L\left(\prod_i h_i(t_i)\ \bigotimes_i Z_i^{\ot b_i}\right)
\end{equation}
is an unnormalized fully PPT weak extension on the
indicated target slots. Before the completely positive
maps the corresponding matrix on $[x_i]^{\ot b_i}$
also has Bose support. Scalars are included.
\end{lemma}

\begin{proof}
The homogeneous binary form
\[
 (X^2+Y^2)^a h\big(X^2/(X^2+Y^2)\big)
\]
is nonnegative and has degree $2a$. It is a sum of
squares of real homogeneous polynomials of degree $a$.
For a nonzero form factor over $\CC$, take half of
each real root multiplicity and one member of each
conjugate pair and use real and imaginary parts.
Averaging over both sign flips separates the parity
components of the squares. Each component has the form
$X^\epsilon Y^\eta q(X^2,Y^2)$ with $\epsilon,\eta\in
\{0,1\}$. Substitute
\[
 X^2=\ip{x}{F x},\quad Y^2=\ip{x}{(\id-F)x},
              \qquad F=\ff^*(\id).
\]
Both are sums of squared linear coordinates. Each
resulting parity square is a sum of $|f(x,\bar x)|^2$
with $f$ of fixed ordinary and conjugate degrees summing
to $a$. Indeed $q$ has matched degrees and the remaining
factors can use ordinary linear forms. On unit vectors
the resulting polynomial is $h(t)$.

Use such a square at each site. Take the reduction of
$X$ to $a_i+b_i$ slots, transpose the conjugate slots
of the amplitude and any desired retained slots.
Contract the $a_i$ slots against the coefficient
vectors of the amplitudes. On each power of the signed
table this gives precisely the required weight.
Every such contraction is positive by the individual
PPT conditions. The untransposed result has Bose support
on the remaining slots. Now apply $\ff_i$ separately to
each retained slot, conjugating Kraus operators on
transposed slots. This preserves every PPT condition
and permutation invariance.
\end{proof}

We also use Cauchy--Schwarz for polynomials in the
$t_i$. If $u,v$ are real polynomials of individual
degrees at most $d'_i$ with $a_i+2d'_i\le k_i$,
then for $h=\prod h_i(t_i)$,
\begin{equation}\label{eq:cs}
              L(huv)^2\le L(hu^2)L(hv^2).
\end{equation}
Indeed homogenize $u,v$ to bidegree $(d'_i,d'_i)$
using powers of $\norm{x_i}^2$. Apply the same
contraction to the product of each weight amplitude
and any linear combination of $u,v$, allowing the
coefficient vector to couple different sites.

Here is the only convergence fact needed. It concerns
the \emph{fixed target spaces}. We give a proof to
keep the PPT condition on the remaining sites explicit.

\begin{lemma}\label{le:round}
Fix $S$. If a Hermitian $W$ is strictly positive on
$K_S$, then $\tr(W\sigma)\ge0$ for every one-copy
marginal of a weak extension with $r+1$ copies at each
site outside $S$ and one copy at sites in $S$, for
some finite $r\ge1$. This holds for larger lengths too.
\end{lemma}

\begin{proof}
Consider first just one site with $n$ copies and
let $R$ denote one register of every other site.
Keep the other copies of those sites in reserve.
Choose a finite informationally complete measurement
on the distinguished site with effects $M_a$ and
Hermitian dual matrices $D_a$ for linear reconstruction.
For example rescale the spanning projectors used after
the definition of $C_\cA$ to sum to the identity,
then take any left inverse. Measure the copies in
order. The random conditional states $\rho_j$ on $R$
after $j$ outcomes form a martingale in the real
Hilbert space of Hermitians with Frobenius norm.
Thus
\[
  \sum_{j=0}^{n-1}\mathbb E\norm{\rho_{j+1}-\rho_j}_2^2
      =\mathbb E\tr(\rho_n^2)-\tr(\rho_0^2)\le1 .
\]
Fix a $j$ with summand at most $1/n$. Given a history
of length $j$, the joint state of the next register
and $R$ minus its product of marginals is
\[
              \sum_a D_a\ot p_a(\rho_{j+1,a}-\rho_j),
\]
where $p_a$ is the conditional probability of outcome
$a$. The average trace norm is at most
$\max_a\norm{D_a}_1\sqrt{\dim R/n}$ by
Cauchy--Schwarz. Invariance and ignoring prior outcomes
give the original one-copy marginal on averaging the
joint states. Replace each joint state by the indicated
product, using as extension of $\rho_j$ the full
conditional state on the other sites. This is still
weakly extendible with all its PPT tests, since conditioning
on effects on the measured site preserves them.

Iterate over the sites outside $S$. This gives a point
of $K_S$ at trace-norm cost $O((r+1)^{-1/2})$ with
only target dimensions in the constant. The fixed
positive minimum of $W$ proves the lemma.
This elementary conditioning argument is related to
the local-measurement arguments in \cite{BH}.
\end{proof}

\section{A cutoff at the success boundary}\label{sec:cut}

For integers $q\ge1$ use the polynomial
\begin{equation}\label{eq:b}
       b_q(t)=\frac{\sin^2(q\theta)}
                     {q^2\sin^2\theta},\qquad
                     t=\sin^2\theta .
\end{equation}
The value at zero is one. The sine recurrence, or
the square of the Chebyshev polynomial of the second
kind, gives degree at most $q-1$ in $t$. On $[0,1]$
we have $0\le b_q\le1$ and $tb_q\le q^{-2}$.
In particular $(1-b_q)/t$ is a nonnegative polynomial
there.

\begin{proposition}\label{pr:branch}
Let $W$ be strictly positive on every $K_S$ for
$S\in\cA$. For each single product operation with
output $p\sigma$,
\begin{equation}\label{eq:branch}
       -p\tr(W\sigma)\ \le\
          C_W\sum_{S\notin\cA}w_S .
\end{equation}
The constant may depend on the family and target
spaces. The empty family is allowed.
\end{proposition}

\begin{proof}
Take one $r\ge1$ working for all $S\in\cA$ in
Lemma~\ref{le:round} and set
\[
 q_i=1+\lfloor(k_i-1)/r\rfloor,\qquad
 g_i=1-(1-b_{q_i})^r .
\]
Both $g_i$ and $1-g_i$ are nonnegative with degrees
at most $k_i-1$. The latter is divisible by $t_i^r$
with nonnegative quotient, and $t_i g_i\le r/q_i^2
\le r^3/k_i^2$. Expand $L(Z)$ into terms
\[
   Y_S=L\left(Z\prod_{i\in S} g_i(t_i)
                    \prod_{i\notin S}(1-g_i(t_i))\right).
\]
Each is positive by Lemma~\ref{le:weight}. For
$S\in\cA$, either the term is zero or at every
$i\notin S$ the factors $t_i^r$ can be replaced by
$r$ additional output slots followed by a trace.
The quotient leaves enough degree for $r+1$ slots.
Consequently $\tr(WY_S)\ge0$ by Lemma~\ref{le:round}.

Every remaining term has trace at most
$r^{3|S|} w_S$. To see this inside $L$, replace
$t_i g_i$ for $i\in S$ by its constant bound and
$t_i(1-g_i)$ elsewhere by one, one site at a time.
Each increase is a product of nonnegative local
polynomials within the degree budget, so has nonnegative
$L$ by Lemma~\ref{le:weight}. Use $L(1)=1$.
The claim follows with $C_W=r^{3m}\norm W_{\op}$.
\end{proof}

For a fixed $\tau$, take $\cA=\{S:w_S>\rk(\tau)\}$.
If nonempty, its body excludes $\tau$ by definition of
$\rk$. Strict separation in the trace-one affine space
gives $W$ with $\tr(W\tau)=-1$ and a positive minimum
on $C_\cA$. Use $W=-\id$ for the empty family.
There are only finitely many choices of $\cA$.
Proposition~\ref{pr:branch} gives the last inequality
of \eqref{eq:main}, uniformly even in a sufficiently
small neighborhood of $\tau$, since $\tr(W\sigma)$
remains at most $-1/2$. The same argument applies to
a sum of $M$ product branches at cost $M$ by linearity.
The branches need not have the same normalized output.

\subsection{A vanishing bound on a face}
Suppose $A$ satisfies the hypotheses of
Theorem~\ref{th:sharp}. Put $R=\{i:k_i\ge2\}$,
$B=[m]\setminus R$, $T_J=\prod_{i\in J}t_i$ and
$f=\tr(AZ)$. For a product weight $h$ of nonnegative
polynomials we will use
\begin{align}
 L(hf)&\ge0 &&(\deg_j h\le k_j-1), \label{eq:a}\\
 L(h t_i f)&\ge\gamma L(h t_i T)
     &&(i\in R,\ \deg_j h\le k_j-1-\id_{j=i}).\label{eq:a2}
\end{align}
These are the one-copy and doubled-site conclusions
of Lemma~\ref{le:weight} applied to the assumptions.
Set $s=\tr(A\sigma)$, so $L(f)=sp$.
Use $q_i=\lfloor k_i/2\rfloor$, $b_i=b_{q_i}(t_i)$
for $i\in R$ and $H=\prod_{i\in R}b_i$.
By \eqref{eq:a2} with $h=(1-b_i)/t_i$, and
\eqref{eq:a} with weight $b_i$,
\[
  \gamma L((1-b_i)T)\le L((1-b_i)f)\le sp.
\]
When $q_i=1$ both left expressions vanish. Expanding
$1-H$ by telescoping and using Lemma~\ref{le:weight}
to discard the preceding $b_j$ factors gives
\[
    L(TH)\ \ge\ p(1-|R|s/\gamma)\ \ge\ p/2
                \quad\text{if }s\le\gamma/(2m).
\]
Cauchy--Schwarz \eqref{eq:cs} with weight $T_B$
and $L(T_B)\le1$ gives
\[
 p^2/4\le L(T_B)\,L(T_B T_R^2 H^2)
             \le L(T_B T_R^2 H^2).
\]
Choose any $i\in R$. By \eqref{eq:a2} with
$h=(T_R/t_i)H^2$ the last expression is at most
$\gamma^{-1}L(T_R H^2 f)$. The degree at $i$ in $h$
is at most $2q_i-2$ and at any other repeated $j$
at most $2q_j-1$. Replacing each $t_j b_j^2$ by
$q_j^{-2}$ in \eqref{eq:a} is allowed by the same
telescoping argument. We conclude that
\begin{equation}\label{eq:edges}
             p^2/4\le \frac{sp}{\gamma}
                        \prod_{j\in R}q_j^{-2}.
\end{equation}
Since $q_j\ge k_j/3$, this proves the claimed upper
estimate, including zero probability at $s=0$.
If $R$ is empty there is no last doubled-site inequality.

\section{An explicit completion with a linear margin}\label{sec:lift}

Let $p(z)=\bigotimes_i[z_i]$ for local unit directions.
Fix a signed table
\[
 \tau=\sum_z c_z p(z),\qquad \rho=\sum_z |c_z|p(z),
 \qquad L_0=\tr\rho .
\]
Here $\tau$ is a density and $L_0\ge1$. Suppose
$\tau-\eta\rho$ is fully PPT as an unnormalized
matrix for $\eta>0$, necessarily $\eta\le1/L_0$.

\begin{theorem}\label{th:linear}
At every profile the one-vacuum construction gives
\[
              \pzero(\tau)\ \ge\
              c_m\frac{\eta}{L_0}\prod_i k_i^{-2},
       \qquad
       c_m=\left(4^m+1+6m4^{m-1}4^{m}\right)^{-1}.
\]
For strictly PPT $\tau$ let
$\lambda=\min_J\lambda_{\min}(\tau^{\Gamma_J})$.
Then one can replace $\eta/L_0$ by
$\lambda/(4^mD^2)$. The lifted matrix is rational
over $\mathbb Q(i)$ for rational input projectors,
coefficients and margin in this field.
\end{theorem}

The main issue is to keep a transposed cross term
between the vacuum and two occupied slots under
control. An estimate on untransposed norms alone
would miss this term.

\subsection{A weighted Fourier identity}
For a local copy count $k\ge1$ use
\[
     N=2k-1,\qquad u_j=(j+1/2)\pi/N,\quad 0\le j<N,
     \qquad w_j=\frac{1}{N^2\sin^2 u_j}.
\]
The identities
\begin{equation}\label{eq:sums}
 \sum_j w_j=1,\qquad
 \sum_j w_j/\sin^2 u_j=(N^2+2)/3
\end{equation}
follow by differentiating the logarithm of the sine
product giving $\prod_j\sin(t+u_j)$ proportional to
$\cos Nt$. Indeed $\sum_j\csc^2(t+u_j)=N^2\sec^2(Nt)$.
Evaluate at zero and twice differentiate there, using
$(\csc^2 t)''=6\csc^4 t-4\csc^2 t$.

\begin{lemma}\label{le:interp}
Set $d=k-1$. For every vector trigonometric polynomial
$H$ supported on frequencies $-d,-d+2,\ldots,d$,
\begin{equation}\label{eq:interp}
      \sum_j w_j[H(u_j)]\succeq
        (1-d/N)[H(0)]+\frac1{Nd}[H'(0)] .
\end{equation}
Omit the last term if $d=0$.
\end{lemma}
\begin{proof}
Write $H(t)=\sum_{s=0}^d v_s\exp(i(2s-d)t)$.
The coefficient of $v_s v_t^*$ in the left side
of \eqref{eq:interp} is $1-2|s-t|/N$.
Indeed the imaginary part vanishes under
$u\mapsto\pi-u$. For $h=|s-t|$ the average of
$\sin^2(hu_j)/\sin^2 u_j$ over the $N$ nodes is $h$,
by squaring the modulus of the geometric sum of $h$
exponentials with frequencies spaced by two.
No nonconstant term survives since $h<N$.

For $1\le r\le d$ put $V_r=\sum_{s\ge r}v_s-\sum_{s<r}v_s$.
Exactly $|s-t|$ of these cuts give opposite signs to
$s,t$. Consequently the left side equals
\[
       (1-d/N)[H(0)]+N^{-1}\sum_{r=1}^d[V_r].
\]
Use $\sum_r V_r=H'(0)/i$ and Cauchy--Schwarz.
\end{proof}

\subsection{One separable operator for all cuts}
Use $E=\CC e\oplus H_{\rm loc}$ with $e$ a real
unit basis vector. For a unit $z\perp e$, write
$x(t,\ph)=e\cos t+\exp(i\ph)z\sin t$ and set
\begin{equation}\label{eq:B}
 B_z=\beta[e]^{\ot k}+
       \sum_j\frac{w_j}{\sin^2u_j}
       \int_0^{2\pi}[x(u_j,\ph)]^{\ot k}
                                      \frac{d\ph}{2\pi}.
\end{equation}
Here $\beta=k^2+(N^2+2)/3$. The trace is
$k^2+2(N^2+2)/3\le4k^2$ by
\eqref{eq:sums}. Its projected first marginal is
exactly $[z]$.

Fix $p$ untransposed and $q$ transposed slots,
$p+q=k$. In the split symmetric space use the
normalized directions $u_{ab}$ for $a,b\in\{0,1\}$.
Take $a$ insertions of $z$ among the $p$ slots and
$b$ insertions of $\bar z$ among the $q$ slots,
all other entries $e$. Sum the distinct placements
and normalize. Omit impossible occupations. Define
\begin{equation}\label{eq:W}
 W_z=2k^2[u_{00}]+p[u_{10}]+q[u_{01}]
                                +(pq/(2k^2))[u_{11}].
\end{equation}

\begin{lemma}\label{le:four}
At every cut $\Gamma$,
$B_z^\Gamma\succeq W_z/2$.
\end{lemma}
\begin{proof}
Put
$v(t,\ph)=x(t,\ph)^{\ot p}\ot\cl{x(t,\ph)}^{\ot q}$
and write $v=\sum_h\exp(ih\ph)v_h(t)$.
Integration separates the projectors on the distinct
charge spaces $h$, indexed by the difference of
the two target occupation numbers.
In charge $+1$, $v_1(t)/\sin t$ is homogeneous in
sine and cosine of degree $k-1$, with value
$\sqrt p\,u_{10}$ at zero. Apply
Lemma~\ref{le:interp} to this vector. Since
$1-d/N\ge1/2$, the charge block dominates
$p[u_{10}]/2$. Charge $-1$ gives $q[u_{01}]/2$.

In charge zero use
\[
           H(t)=\frac{v_0(t)-\cos^k(t)u_{00}}{\sin t}.
\]
Again this is homogeneous of degree $k-1$.
Its derivative at zero is $\sqrt{pq}\,u_{11}$,
since the only two-insertion term of charge zero
uses one insertion on each side.
Write $U_0$ for the charge-zero contribution of
the sum in \eqref{eq:B}, after transposition.
Using $[a-b]\preceq2[a]+2[b]$ and \eqref{eq:sums},
\[
     \sum_j w_j [H(u_j)]\preceq
                          2U_0+2(N^2+2)[u_{00}]/3 .
\]
Apply \eqref{eq:interp} and add the vacuum term.
This block dominates
$k^2[u_{00}]+pq[u_{11}]/(2Nd)$, with the second
term omitted if $d=0$. Since $Nd\le2k^2$ this
completes the proof. All other charges give
positive operators.
\end{proof}

\subsection{Rational evaluation}
For $0\le h\le t\le k$ set
\[
   B_{t,h}=\sum_j\sin^{2h-4}u_j\cos^{2(t-h)}u_j.
\]
The phase integral requires equal numbers $h$ of
occupied row and column slots. The coefficient per
placement is $B_{k,h}/N^2$ plus the initial $\beta$
for $h=0$, with $h$ copies of the entries of $[z]$
after matching the occupied positions. Compute
\begin{align*}
  B_{0,0}&=(N^4+2N^2)/3,& B_{1,1}&=N^2,\\
  B_{t,t}&=N\binom{2t-4}{t-2}/4^{t-2}\quad(t\ge2),
        & B_{t,h}&=B_{t-1,h}-B_{t,h+1}\quad(h<t).
\end{align*}
The diagonal uses the Fourier constant of
$\sin^{2t-4}$, since the other frequencies average
to zero. These formulas avoid a choice of a number
field for the nodes.

\subsection{One excitation and its completion}

\begin{proof}[Proof of Theorem~\ref{th:linear}]
Let $R_i$ send a target vector to the unnormalized sum
of its $k_i$ insertions among vacua, and $R=\bigotimes_i R_i$.
The projected first marginal of $R_i[z]R_i^*$ is $[z]$.
At a single site and cut as before, direct expansion gives
\begin{equation}\label{eq:R}
 (R_i[z]R_i^*)^\Gamma=p[u_{10}]+q[u_{01}]
       +\sqrt{pq}\,(u_{11}u_{00}^*+u_{00}u_{11}^*) .
\end{equation}
The off-diagonal entry is the geometric mean of the
two corresponding diagonal weights in $W_z$.
Thus \eqref{eq:R} has the form $W_z^{1/2}JW_z^{1/2}$
with $\norm J_{\op}\le1$. Impossible occupations always
have coefficient zero.

Put $Y=\tau-\eta\rho$, $N_0=RYR^*$, and at an arbitrary
fixed cut put $W_*=\sum_z |c_z|\bigotimes_i W_{z_i}$.
Taking tensor products of the contractions $J$ and
using $|c_z-\eta |c_z||\le2|c_z|$ gives
\begin{equation}\label{eq:signed}
       |x^*N_0^\Gamma y|\le
                    2\sqrt{x^*W_*x}\sqrt{y^*W_*y}
\end{equation}
by Cauchy--Schwarz over $z$.
Let $P$ project onto the occupations with at least
one target slot at every site, and $Q=\id-P$.
Then $W_*$ commutes with $P$ and
$PN_0^\Gamma P\succeq0$. Indeed every off-diagonal term
in \eqref{eq:R} has a vacuum on one side. What
survives consists of the single-occupation blocks.
Each is a positive multiple of an isometric image of
$Y^{\Gamma_J}$, with $J$ the sites having occupation
$(0,1)$. This uses the full PPT assumption on $Y$.

Take the separable matrices, with factors in site order,
\[
 U=\sum_z |c_z|\bigotimes_i B_{z_i},\qquad
 F=\sum_z |c_z|\sum_i k_i^2[e_i]^{\ot k_i}
                                   \ot\bigotimes_{j\ne i}B_{z_j}.
\]
With $a=2^{-m}$, Lemma~\ref{le:four} gives
\[
              U^\Gamma\succeq a W_*,\qquad
              F^\Gamma\succeq a QW_*Q .
\]
For the second inequality, each occupation in $Q$
charged by $W_*$ has at least one fully vacant site.
The corresponding summand of $F$ uses half the
vacuum weight of \eqref{eq:W} at that site.

Set $t=(2+4/(\eta a))/a$ and
$X_0=\eta U+N_0+t F$.
For $s^2=(Px)^*W_*Px$ and $r^2=(Qx)^*W_*Qx$, the
preceding inequalities and \eqref{eq:signed} give
\[
       x^*X_0^\Gamma x\ \ge\
           \eta a s^2-4sr+(ta-2)r^2
                =(\sqrt{\eta a}\,s-2r/\sqrt{\eta a})^2.
\]
This holds at every cut with the same $t$.
The original matrix has Bose support. Its projected
first marginal is $\eta\rho+Y+0=\tau$.
Write $K=\prod_i k_i^2$. Then
\[
  \tr U\le4^m L_0 K,\quad
  \tr F\le m4^{m-1} L_0 K,\quad
  \tr N_0=(\prod_i k_i)\tr Y\le K.
\]
Since $t\le6/(\eta a^2)$, normalization gives the first
bound. The rationality follows from the recurrence
and the unnormalized insertions.

For the second bound use the basis expansion of $\tau$.
A diagonal matrix unit costs one projector, and every
off-diagonal matrix unit costs at most two in absolute
coefficient sum by the polarization identity with the
four relative phases $1,-1,i,-i$. Tensor these
expansions and take real parts of the coefficients by
Hermiticity. The sum of absolute entries of $\tau$ is
at most $D$ by Cauchy--Schwarz and $\tr(\tau^2)\le1$.
Thus $L_0\le2^m D$. Each transpose of $\rho$ is positive
of trace $L_0$, so $\eta=\lambda/L_0$ is admissible.
\end{proof}

The construction also covers singular $\tau$ if it
has a signed table whose product terms after each
partial transpose lie in the corresponding range of
$\tau$. Indeed a small positive multiple of $\rho$
can then be subtracted on the finitely many supports.
For the converse for projection at sufficiently large
profiles see the separate facial argument \cite{Face}.

\section{Combining rates and approaching faces}\label{sec:combine}

\begin{proof}[Completion of the proof of Theorem~\ref{th:rates}]
Suppose $\tau\in\operatorname{int} C_\cA$. Write
$\tau=(1-\alpha)\xi+\alpha\omega$ with $\alpha>0$,
$\xi\in C_\cA$ and $\alpha<1$. Use a finite decomposition
of $\xi$ into products $\rho_S\ot p(z_{S^c})$ as in
the definition of $K_S$. In each such branch, mix the
PPT factor with enough white to make it strictly PPT.
More precisely, with $D_{S^c}=\prod_{i\notin S}d_i$
we can include an extra
\[
      \frac{\alpha}{D_{S^c}}\,
                  \omega_S\ot p(z_{S^c})
\]
alongside $(1-\alpha)\rho_S\ot p(z_{S^c})$.
The remainder of $\alpha\omega$ in the branch is
separable by a local basis containing the $z_i$.
The new normalized PPT factor has minimum eigenvalue
at least $\alpha/D$ at every cut. For $S=\varnothing$
the entire branch is already separable.

Apply Theorem~\ref{th:linear} on the sites of each
nonempty $S$ and prepare pure powers outside $S$.
Use the same vacuum projections throughout. All
branches of the resulting decomposition succeed with
probability at least $c(\alpha)w_\cA$, with the
constant uniform for the fixed dimensions. To obtain
the prescribed branch weights $\pi_j$ after success,
take initial weights proportional to $\pi_j/p_j$
for branch probabilities $p_j>0$. The resulting
harmonic mean is at least the smallest $p_j$.
Maximize over the finitely many families. This proves
the first inequality in \eqref{eq:main}, uniformly on
a small ball preserving all the indicated interiors
and a common $\alpha>0$. The upper bound and its
local uniformity were proved after
Proposition~\ref{pr:branch}.

For the best nearby output move the center slightly
toward $\omega$. This makes all memberships interior
at once, proving the lower bound for the supremum.
For the worst output, take a ball of strictly PPT
states as above and consider
$\cA=\{S:w_S>\rk^\circ(\tau)\}$. If nonempty,
$\tau$ is outside the interior of $C_\cA$. Choose
one point of the ball outside $C_\cA$ for each such
possible family. Proposition~\ref{pr:branch} applied
to a strict separator there gives the upper bound for
the infimum, with the maximum of finitely many constants.
For the empty family the bound one suffices.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:sharp}]
At every transpose the white mixture has eigenvalues
at least $\delta/D$. Theorem~\ref{th:linear} therefore
gives the lower estimate. The upper follows from
\eqref{eq:edges}, since $s=\delta\tr(A\omega)$.
The functional cannot vanish at the interior point
$\omega$ because it has a positive gap on the stated
marginals, including $\omega$.
\end{proof}

\subsection{An invariant example and two order statistics}
This example assumes the reflection theorem in the unpublished
companion note~\cite{Star}. The five main theorems are independent
of this example.
Fix an anchor $a$ among $m\ge4$ parties of common
dimension $d\ge3$. Let $k_{(1)},k_{(2)}$ be the two
smallest copy counts \emph{excluding} the anchor,
counting ties. There exist collectively unitary-invariant
states for which both probabilities are
\[
                   \Theta((k_{(1)}k_{(2)})^{-2})
\]
for every choice of counts. This illustrates the role
of alternative preparations in \eqref{eq:rates}.

Indeed, the reflection construction in
\cite[Copy profiles]{Star} gives a state interior to
$K_{\{i,j\}}$ for every distinct $i,j\ne a$, outside
the convex hull of all Bose tests keeping just $a,b$
single and doubling the others, $b\ne a$. The interior
claim follows there from the stronger preparation
neighborhood with one Tiles resource on any such pair.
For our example it suffices even to mix the stated
state slightly toward white, since the excluded hull
is compact. If $S$ contains at most one nonanchor,
$K_S$ is contained in the excluded hull by copying
the product factors. Thus every family covering this
target must include a set containing at least two
nonanchors. Its weight is at most the displayed rate.
Conversely the cheapest such pair works by itself,
with interior membership. Theorem~\ref{th:rates}
proves the assertion. All partial transposes have
the same rates, by invariance of these bodies under
partial transpose.

\subsection{Examples with an obstruction at every site}

For a fully PPT state $\tau_0$ consider
\begin{equation}\label{eq:face}
       A=\sum_{J\subseteq[m]}
               (\Pi_{\ker\tau_0^{\Gamma_J}})^{\Gamma_J}.
\end{equation}
Here $\Pi$ denotes orthogonal projection. The zero
set on $\PP$ consists precisely of states whose
transposed ranges are contained in the corresponding
ranges of $\tau_0$. Each can be subtracted from $\tau_0$
in a small positive multiple while preserving all
PPT inequalities. Thus if $\tau_0$ is extreme, this
zero set is a singleton.

Suppose such an extreme state has a weak extension
to two copies of site $i$. Conditioning on an
arbitrary effect on the extra copy leaves a fully
PPT operator on the original systems. The complementary
effect and extremality force both operators to be
multiples of $\tau_0$. By spanning the extra copy's
Hermitians with effects, the extension is product
between $\tau_0$ and the extra copy. Equality of the
two marginals forces $\tau_0$ to be product across
$i$ versus the rest. Consequently at each nonproduct
site the weak two-copy set misses the zero set.
Compactness gives a common positive gap over these
finitely many sites. This proves the extreme-state
claim after Theorem~\ref{th:edge}. For Tiles use the
normalized projection off the five orthogonal product
vectors in \cite{Tiles}. It is PPT entangled of rank
four, hence extreme by \cite{CD}.

\subsection*{A rational family from Tiles}
Here is a small example of the explicit families sought
in \cite[Sec.~VI]{Z}. For the full dimension range see
\cite[Theorem~3]{Lift}. Write $P$ for the sum of the
five normalized Tiles projectors and put
\[
 \delta=1/8192,\qquad
 \tau=(1-\delta)(\id_9-P)/4+\delta\id_9/9 .
\]
The five local vectors on either side, up to order and
normalization, are $e_0,e_0-e_1,e_2,e_1-e_2,e_0+e_1+e_2$.
In lexicographic order of index triples their normalized
Gram determinants are
\[
 1/2,\ 1/4,\ 1/6,\ 1/2,\ 1/3,\ 2/3,\ 1/4,\ 2/3,\ 3/4,\ 1/6 .
\]
In particular each is at least $1/12$. The two largest
eigenvalues have product at most $9/4$ by the trace,
so the smallest is at least $1/27$. A unit vector has
squared overlap strictly below $1/81$ with at most two
members of the frame. For each pure product at least one
of the five indices therefore has both overlaps squared
at least $1/81$. Thus $W=P-\id_9/6561$ is nonnegative
on separable states and has operator norm at most one.
All partial transposes fix $\tau$, and
$\tr(W\tau)=5\delta/9-1/6561<0$.

Use the nine coordinate products with weights
$(1-\delta)/4+\delta/9$ and the five Tiles products
with weights $-(1-\delta)/4$. This gives
$L_0=14(1-\delta)/4+\delta$. Each transpose of $\rho$
has norm at most $L_0$, so $\eta=\delta/(9L_0)$ is
admissible. For every $a,b\ge1$ the construction of
Theorem~\ref{th:linear} now gives a rational source
on $\sym^a\CC^4\ot\sym^b\CC^4$ with every individual
cut PPT. Denote its one-copy marginal by $\xi_{a,b}$.
The zero extension of $W$ onto the sectors containing
a vacuum stays nonnegative on separable inputs by local
projection. Testing against it and using $c_2=1/785$
gives
\[
 \inf_{\sigma\ \mathrm{separable}}\|\xi_{a,b}-\sigma\|_1
 \ \ge\
 \left(\frac1{6561}-\frac{5\delta}9\right)
 \frac{c_2\delta}{9L_0^2 a^2 b^2}
 =\frac{18188}{152399110779941265\,a^2 b^2}.
\]
This construction uses a vacuum on both sides.

\subsection*{Qubit examples}
There are also elementary examples on every number of
qubits $m\ge3$. Let $X,Y,Z$ now denote the Pauli
matrices. Take the three words
\[
 (P_1,P_2,P_3)=
 \begin{cases}
       (X^m,Y^m,Z^m),&m\text{ odd},\\
       (X^m,Y^{m-1}X,YZ^{m-3}XY),&m\text{ even},
 \end{cases}
\]
with juxtaposition denoting a tensor product. Put
$V=(P_1+P_2+P_3)/\sqrt3$, $\tau_0=2^{-m}(\id+V)$
and $A=\id-V$. The words anticommute pairwise at
an odd number of positions at least three. Partial
transposes change only signs, so $V$ and its
transposes square to $\id$. This proves full PPT,
$A\succeq0$ and $\tr(A\tau_0)=0$. All proper
marginals are maximally mixed.

For clarity we include the single-copy obstruction
from \cite{Graph}. Fix a site with two copies. For
a word $P_j$ let $P_{j,a}$ use copy $a$ there.
For real coefficients $c_j$ consider
$F_a=\sum c_j P_{j,a}$. Let $\rho$ be the weak
extension and write $x=\tr(\rho F_1)=\tr(\rho F_2)$.
Partition the words into groups $G$ by their letter
at this site. We claim
\begin{equation}\label{eq:qubit}
                       |x|\le\max_G \norm{c_G}_2 .
\end{equation}

For each nonempty group with common letter $\sigma_a$,
write $P_j=\sigma_a\ot R_j$ and form
$U_a=\sum_{j\in G_a}v_{aj} R_j$ with
$v_a=c_{G_a}/\norm{c_{G_a}}_2$ or any real unit vector
if the denominator is zero. For every subset $J$ of
the remaining sites the $U_a^{\Gamma_J}$ are commuting
involutions. Within a group the remaining words
anticommute, and between groups they commute.

Transpose $\rho$ on $J$ and condition the two copies
on the simultaneous signs of these involutions,
supplying independent fair signs for empty groups.
Each conditional pair is PPT, using the additional
cut transposing the second copy. Change both Bloch
coordinate frames by these signs. This preserves
PPT because any coordinate sign change comes from
a Pauli conjugation, possibly composed with transpose,
and both copies use the same change.
Average over outcomes and uniformly over $J$.
The corrected pair has identical single-copy means
$m_a=\tr(\rho(\sigma_a^{(1)}\ot U_a))$, or zero
for empty groups. Mixed two-copy correlations vanish.
Indeed, for $a\ne b$ they use
$U_a^{\Gamma_J}U_b^{\Gamma_J}$. Moving the transpose
back to their product gives a minus sign at each
transposed position with unequal letters in a pair
of contributing words. At least one such remaining
position exists, giving cancellation over $J$.
The averaged pair is therefore
\[
 \xi=\tfrac14\left(\id+\sum_a m_a
       (\sigma_a\ot\id+\id\ot\sigma_a)+
                         \sum_a u_a\sigma_a\ot\sigma_a\right)
\]
for some real $u_a$. For arbitrary signs $s_a$, put
$B_0=\id-\sum_a s_a\sigma_a$ and
$\ket{B_0}=\sum_{ij}(B_0)_{ij}\ket{i}\ket{j}$.
By the Pauli relations
$\tr B_0^2=8$, $\tr(B_0^2\sigma_a)=-4s_a$ and
$\tr(B_0\sigma_a B_0\sigma_a)=0$. Thus
\[
        0\le\bra{B_0}\xi^{\Gamma_2}\ket{B_0}
                                    =2(1-\sum_a s_a m_a).
\]
It follows that $\sum_a|m_a|\le1$, proving
\eqref{eq:qubit} by $x=\sum_a\norm{c_{G_a}}_2 m_a$.
No site has three equal letters. At $c_j=1/\sqrt3$
this proves the common gap $\gamma=1-\sqrt{2/3}$.
Thus \eqref{eq:sharp} holds on qubits for every
nontrivial profile and every $m\ge3$, with a single
family per $m$.

\section{The cost of sending the result back}

Only Bob is repeated in this section. By a finite
LOCC tree we mean a finite tree of public outcomes.
All private systems, including classical records,
may be retained and used locally. Sending an outcome
means applying a local instrument, with the sum of
the branches trace preserving. At each leaf the
output is obtained by local channels. Allow any
shared classical randomness independent of the input,
by conditioning on it. For a tree define $M$ to be
one at a leaf, the sum of the child values at a Bob
message and the maximum at an Alice message. Thus
$M\le 2^b$ if at most $b$ binary symbols are sent
from Bob on any path.

\begin{lemma}\label{le:strategy}
All leaves can be partitioned into $M$ collections.
In each collection a leaf has output
$u_j p_j\sigma_j$ where $\sum_j u_j\le1$ and
$p_j\sigma_j$ is an output of one product operation
on a normalized PPT Bose source of the same profile.
Zero terms may be discarded.
\end{lemma}
\begin{proof}
Induct up the tree. At Bob take disjoint lists of
collections. At Alice pad the lists with empty
collections and unite corresponding entries.
Each resulting collection uses at most one outgoing
edge at every Bob node. Compose the entire Alice
operation along each such path, treating these Bob
outcomes as prescribed. These compositions form a
subinstrument, since Alice's local instruments are
complete and no branching occurs at Bob in the
collection. They can be applied to the original
source before the Bob operations, by commutation on
each fixed path. Their probabilities are $u_j$ with
sum at most one. Conditioning at Alice preserves
Bose support at Bob and all PPT conditions. Now
apply the composed trace-nonincreasing operation at
Bob to his one available copy. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:opening}]
The two-site rates of Theorem~\ref{th:rates} are
both $k^{-2}$ for the stated target. For the lower
construction project Alice's single register first,
during preparation of the input. This succeeds with
probability at least that of the joint event, and
conditioning leaves a normalized source at which
Bob's success alone has at least the old joint
probability.

Choose a Hermitian $W$ with $\tr(W\tau)=-1$ and strictly
positive expectation on all separable states. In
Proposition~\ref{pr:branch} use all proper subsets.
Every leaf of Lemma~\ref{le:strategy} contributes at
most $C_W u_j/k^2$ to the negative of this expectation.
For each fixed seed sum this bound and use
$M\le 2^b$. Averaging over the independent seed now
gives $1\le C_W 2^b/k^2$.

For the upper bound choose $\epsilon>0$ sufficiently
small that $\tau'=(\tau-\epsilon\omega)/(1-\epsilon)$
is strictly PPT. Use independent trials with this
target, each requiring only a success outcome at Bob
of probability at least $c/k^2$. Tensoring sources
and regrouping the local factors preserves the PPT
Bose extension. Indeed a simultaneous copy permutation
fixes the support, and transposing any grouped slot
transposes the corresponding slot of every trial.
Bob announces the first successful index or failure
of all trials. The output on success is exactly
$\tau'$ and on failure both parties prepare white
states. With $\lceil k^2\ln(1/\epsilon)/c\rceil$
trials, failure has probability at most $\epsilon$.
Bob may randomly discard some successes to make it
exactly $\epsilon$, using the failure message.
This prepares $\tau$ and proves both claims.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:edge}]
Use a supporting functional as in Theorem~\ref{th:sharp},
with $s_*=\tr(A\omega)>0$. The positive gap follows
from compactness. The probability assertion follows
from that theorem, again preconditioning at Alice.
For a deterministic protocol at $\tau_\delta$ at least
half the output mass comes from leaves with
$\tr(A\sigma_j)\le2\delta s_*$ by nonnegativity and
the mean. This argument includes any independent
random seed. For $\delta$ small these leaves have
$p_j\le C\delta/k^2$ by \eqref{eq:edges}. Use
$M\le2^b$ for each seed before averaging to obtain
$1/2\le 2^b C\delta/k^2$. At zero noise almost every
successful leaf would have to lie in the zero face,
which is impossible.

To reach the matching upper bound without a logarithmic
loss in the number of trials, start with a bank of
zero trials that returns white, with noise $e_0=1$.
Given a bank returning $\tau_{e_n}$, prepend an
independent trial for $\tau_{e_n/2}$ with Bob success
probability $p\ge c e_n/(2k^2)$, by
Theorem~\ref{th:linear}. On failure use the old bank.
Thus
\[
       e_{n+1}=e_n(1-p/2)
          \le e_n-\frac{c e_n^2}{4k^2},
       \qquad e_n\le(1+cn/(4k^2))^{-1},
\]
the latter by taking reciprocals. All trials can be
chosen in advance. For $n$ of order $k^2/\delta$
one has $e_n\le\delta$. Restore the stated noise by
mixing with white, using the same failure symbol.
One message with at most $n+1$ values proves the
upper bound.
\end{proof}

\subsection*{Scope and reproducibility}
The estimates concern source optimization and exact
normalized targets. They give no efficient preparation
cost for the source. In the communication construction
the local dimensions may grow exponentially in the
number of trials. The multiparty bounds concern a
single product of success maps. The optimal cost
for several communicating repeated sites is a separate
problem. On the boundary of the convex bodies the
two rates in \eqref{eq:main} can differ. No general
identity for the exact probability there is assumed.

The arithmetic checks in \nolinkurl{verify/filtering.py}
are supplemental to the proofs. They use the rational
recurrences, occupation matrices and polynomial
coefficients. The accompanying \nolinkurl{verify/check.py}
checks the explicit example and finite slot transposes.
OpenAI Codex contributed extensively to discovery, proof checks
and writing. The text is primarily AI-generated. This preprint
has not undergone human verification or peer review.

\end{document}